\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Monotone transport and planar measure discrepancy},pdfauthor={Research investigation}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\pref}{\mathrm{pref}}
\newcommand{\rect}{\mathrm{rect}}

\title{The planar Gates of Hell problem:
an optimal-order discrepancy bound for
arbitrary probability measures}

\author{Bal\'azs Maga (contributor)}

\date{30 November 2026}

\hypersetup{
  pdftitle={The planar Gates of Hell problem},
  pdfauthor={Balazs Maga}
}
\begin{document}
\maketitle
\begin{abstract}
We give a recursive construction which, for every doubly stochastic
\(n\times n\) matrix \(A\), produces a permutation matrix \(P\) with
prefix-sum error at most \(\frac12\lceil\log_2 n\rceil\).
The construction transports a fractional child measure monotonically
to the available unit atoms and then rounds cumulative masses in one
dimension. The child error remains between zero and the parent error,
up to one half. A recursive interval estimate prevents a second
logarithmic loss. It follows that every Borel probability measure on
the square admits an equal-weight \(n\)-point approximation with star
discrepancy at most \((\frac12\lceil\log_2n\rceil+1)/n\), and rectangle
discrepancy at most \((2\lceil\log_2n\rceil+4)/n\).
Approximating points may lie outside the original support. The rounding argument
is finite-dimensional and applies to arbitrary real matrix entries.
Together with Schmidt's classical planar lower bound for Lebesgue
measure, this settles the order-of-magnitude version of the
planar Gates of Hell problem. The central existence theorems have also been
formalized in Lean 4. The scope of the formalization
and the available verification evidence are discussed
in the appendix. The Lean source files will be made
publicly available separately.
\end{abstract}

\paragraph{Research provenance.}
The contributor initiated and directed the research
investigation. The mathematical proof, the Lean
formalization, and the manuscript were generated
using ChatGPT. The expanded manuscript includes
an AI-assisted mathematical and bibliographic audit.
The scope and limitations of the verification
are described in the appendix. The contributor is currently working towards a thorough human understanding and independent verification of the arguments, with the intention of preparing a subsequent arXiv submission.

\section{Introduction and position in the literature}\label{sec:intro}
The problem of approximating an arbitrary probability measure by an
empirical measure of prescribed size arises naturally in geometric
discrepancy and quasi-Monte Carlo integration. For a fixed dimension
$d$, put
\[
 E_{n,d}^*(\mu)=\inf_{z_1,\ldots,z_n\in[0,1]^d}
 \sup_{t\in[0,1]^d}\left|\mu([0,t])-\frac1n\sum_{i=1}^n
 \mathbf 1_{[0,t]}(z_i)\right|,
 \qquad W_d(n)=\sup_{\mu} E_{n,d}^*(\mu),
\]
where $[0,t]=\prod_{j=1}^d[0,t_j]$ and the last supremum is over all
Borel probability measures. All constants in estimates for $W_d$ must
be independent of the measure, including when it depends on $n$.
Throughout, $\log$ without a subscript denotes the natural logarithm.

\subsection{The historical gap}
For Lebesgue measure $\lambda_d$, classical low-discrepancy constructions
(such as Halton constructions; see \cite{Halton,ABN}) give an upper
bound of order $(\log n)^{d-1}/n$. In dimension two, Schmidt's theorem
\cite{Schmidt} gives the matching lower bound, so
\begin{equation}\label{eq:schmidt}
 E_{n,2}^*(\lambda_2)\asymp \frac{\log n}{n}\qquad(n\ge2).
\end{equation}
The classical bound extends to multisets and closed prefixes: if needed,
perturb coincident points to distinct points by arbitrarily small amounts.
For the continuous uniform CDF, sandwiching the perturbed empirical
CDF between shifted prefixes of the original empirical CDF changes its
upper discrepancy bound by at most the uniform CDF's modulus of
continuity. Points on the boundary can be moved into the square in
this argument, and strict-prefix queries follow by one-sided limits.

For arbitrary measures, the historical sequence of upper bounds is
rather different. Beck's 1980s work gave a bound with logarithmic
exponent $2d$ (and also a version with exponent $d+2$;
see \cite{Beck89,AD,ABN}). Aistleitner and Dick \cite{AD} proved
$W_d(n)=O_d((\log n)^{(3d+1)/2}/n)$ with an explicit constant.
Aistleitner, Bilyk and Nikolov \cite[Theorem 1]{ABN}, using the
transference principle and Nikolov's bound for combinatorial discrepancy
\cite{Nikolov}, improved this to
\begin{equation}\label{eq:abn}
 W_d(n)=O_d\left(\frac{(\log n)^{d-1/2}}{n}\right).
\end{equation}
In the plane, the exponent in \eqref{eq:abn} is $3/2$, leaving a
factor of $\sqrt{\log n}$ relative to \eqref{eq:schmidt}.
Lower bounds for measures with densities, such as Chen's extensions
of Roth's method \cite{Chen}, and work on special measures and
low-dimensional discrepancy formulas \cite{FGW,Weiss}, do not give
the uniform planar upper bound sought here. The related work of
Brandolini, Colzani and Travaglini \cite{BCT} concerns different test
sets (balls in a torus) and discrepancy norms; it should not be
confused with the rectangular star-discrepancy problem.

A particularly direct antecedent is Fairchild, Goering and Wei\ss
\cite[Theorem 1.5 and Remark 1.7]{FGW}. They establish the optimal
order in dimension one and explicitly discuss the possibility that
arbitrary planar probability measures admit an $O(\log N/N)$
star-discrepancy estimate. They explain why the classical duality
between one-dimensional sequences and planar point sets for Lebesgue
measure does not directly extend to arbitrary measures: the proof uses
the product structure of Lebesgue measure. Our bound establishes the
estimate discussed in their Remark 1.7, with a universal constant and
with control of both strict and closed endpoints. The one-dimensional
transport principle in their Lemma 1.8 is also closely related to our
reduction by monotone marginal maps, but the latter alone does not
solve the approximation problem for a general copula.

\subsection{Which Gates of Hell problem is being resolved?}
In the introduction of \cite{ABN} the authors ask whether the
worst-case minimal discrepancy for nonuniform measures is greater
than that for Lebesgue measure. Their question is motivated explicitly
by the gap in the logarithmic exponents, and they name it the Gates
of Hell problem in the acknowledgements. A precise asymptotic
formulation in dimension $d$ is
\begin{equation}\label{eq:gates}
 \text{Does there exist }C_d<\infty\text{ such that }
 W_d(n)\le C_d E_{n,d}^*(\lambda_d)\quad(n\ge2)?
\end{equation}
Our answer to \eqref{eq:gates} for $d=2$ is affirmative, or,
equivalently, negative to the question whether some measures are
asymptotically harder by an unbounded factor. This is a minimax
statement, stronger than a pointwise $O_\mu(\log n/n)$ bound.
The upper bound proved here does not require the measure to be fixed
as $n$ grows.

The strictly stronger statement $W_d(n)=E_{n,d}^*(\lambda_d)$ for
all $n$ is not the assertion proved here. In fact, for the closed
star convention this exact statement fails already at $d=2,n=1$.
To see this, consider the permuton $\mu_-$ which is the law of
$(X,1-X)$ for $X$ uniform on $[0,1]$. Its CDF is
$F_-(s,t)=\max(0,s+t-1)$. For any permuton with CDF $F$, the star
error of the single node $(a,b)$ is
\[
 \max\{a,b,1-F(a,b)\}.
\]
Indeed, prefixes excluding the node have supremal mass $\max(a,b)$,
by the marginal constraints and one-sided limits; prefixes containing
it have minimum mass $F(a,b)$. For $\mu_-$ this expression is minimized
at $(2/3,2/3)$ and equals $2/3$: writing $M=\max(a,b)$, the error is
at least $\max(M,1-\max(0,2M-1))$, whose minimum is $2/3$.
For $\lambda_2$ the same minimization gives
$(\sqrt5-1)/2$, by minimizing $\max(M,1-M^2)$ and taking $a=b=M$.
Thus exact finite-$n$ extremality is different from the sharp order
claim. This example concerns star discrepancy, not an assertion of
strict inequality for all-rectangle discrepancy or for large $n$.

\subsection{Recent higher-dimensional developments}
Ullrich \cite[Theorem 1.1]{Ullrich}, in a preprint dated 27 November
2026, proves that for each $d\ge3$ and all sufficiently large $n$ there
exists a probability measure supported on $O_d(n\log n)$ points for
which even an $n$-node quadrature rule with arbitrary real weights
has star discrepancy at least
\[
 c_d\frac{(\log n)^{d-1}}{n(\log\log n)^{\chi_d}}
\]
for a finite dimension-dependent exponent $\chi_d$. In conjunction
with the improved Lebesgue-measure upper bounds cited in his paper,
this separates the two approximation problems by an unbounded
factor. His Corollary 1.2 further gives a single countably supported
measure exhibiting a separation along infinitely many sizes.
The stated lower-bound theorem is restricted to $d\ge3$; illustrations
and auxiliary estimates in dimension two are not a planar
superlogarithmic lower bound. Our result rules out precisely such a
planar separation in the equal-weight setting. Since equal weights
are an admissible special case of arbitrary weights, it also rules
out an $\omega(\log n/n)$ lower bound for the unrestricted weighted
problem. A comparison with the \emph{optimal weighted} Lebesgue
benchmark would require a weighted lower bound, which we do not
assert or use here.

\subsection{The role of the combinatorial problem}
Tusn\'ady's problem concerns a different minimax quantity:
\[
 \Delta_2(N)=\sup_{|X|=N}\min_{\chi:X\to\{-1,1\}}
      \sup_R\left|\sum_{x\in X\cap R}\chi(x)\right|,
\]
where $X$ is a prescribed finite point set. Nikolov's upper bound
is $O(\log^{3/2}N)$ \cite{Nikolov}. In October 2026, Wei
\cite{Wei} announced a matching planar lower bound, even for
random point sets with high probability. Recent preprints of
Wengiel and Lei \cite{Wengiel,Lei} report matching bounds also in
higher dimensions. We cite these as recent preprint claims, not as
independently verified proofs.

If $X$ has $2n$ elements and $Y\subset X$ has $n$ elements, let
$\mu_X$ and $\mu_Y$ be the uniform probability measures on them.
For the coloring $+1$ on $Y$ and $-1$ on $X\setminus Y$,
\[
 \mu_Y(R)-\mu_X(R)=\frac1{2n}\sum_{x\in X\cap R}\chi(x).
\]
Thus Wei's lower bound, if confirmed, gives examples where halving
by selecting a subset costs $\Omega(\log^{3/2}n/n)$, while our
construction permits $O(\log n/n)$ by moving the nodes. This
illustrates why the free-node problem is not equivalent to
Tusn\'ady's problem. We do not infer a lower bound for every possible
support-restricted multiset or arbitrary weighted configuration
from a result about two-colorings.

Our approach departs from the coloring/transference method: it
preserves the marginal totals but may change the pairing of the
coordinates. The core is an ordered child-splitting estimate with
a signed error interval, followed by a balanced recursion.

\section{Statements and conventions}
For an \(n\times n\) matrix \(C\), set
\[
\|C\|_{\pref}=
\max_{0\le i,j\le n}\left|\sum_{a=1}^{i}\sum_{b=1}^{j}C_{ab}\right|.
\]
Empty sums are zero. A doubly stochastic matrix is nonnegative with
every row and every column sum equal to one. A permutation matrix
\(P_\pi\) has \((P_\pi)_{i,\pi(i)}=1\).

\begin{theorem}[Prefix rounding]\label{thm:matrix}
For every doubly stochastic \(n\times n\) real matrix \(A\), there is
a permutation \(\pi\in S_n\) such that
\begin{equation}
\boxed{\|P_\pi-A\|_{\pref}\le\frac12\lceil\log_2 n\rceil.}
\label{eq:matrix}
\end{equation}
The construction is allowed to put permutation entries in zero cells
of \(A\).
\end{theorem}

For a Borel probability \(\mu\) on \([0,1]^2\), write
\[
e_n^*(\mu)=\inf_{z_1,\ldots,z_n}
\sup_{s,t\in[0,1]}
\left|\mu([0,s]\times[0,t])-
\frac1n\sum_{r=1}^n\mathbf1_{\{z_r\in[0,s]\times[0,t]\}}\right|.
\]
Let \(e_n(\mu)\) use all axis-parallel rectangles instead. We use
closed prefixes, retaining the boundary faces of the square. Other
rectangle endpoint choices are obtained by one-sided limits. Repeated
nodes are permitted. Inclusion--exclusion gives
\(e_n(\mu)\le4e_n^*(\mu)\).

\begin{corollary}[Arbitrary measures]\label{cor:measure}
For every Borel probability \(\mu\) on \([0,1]^2\) and every integer
\(n\ge1\),
\begin{equation}
\boxed{
e_n^*(\mu)\le\frac{\frac12\lceil\log_2n\rceil+1}{n},\qquad
e_n(\mu)\le\frac{2\lceil\log_2n\rceil+4}{n}.}
\label{eq:measure}
\end{equation}
In particular, no sequence of measures can have
\(\limsup_n ne_n(\mu_n)/\log n=\infty\).
\end{corollary}

\begin{corollary}[Sharp minimax order]\label{cor:sharp}
With $\lambda_2$ denoting Lebesgue measure, for $n\ge2$,
\[
 \sup_{\mu}e_n^*(\mu)\asymp e_n^*(\lambda_2)
 \asymp \frac{\log n}{n},\qquad
 \sup_{\mu}e_n(\mu)\asymp e_n(\lambda_2)
 \asymp \frac{\log n}{n}.
\]
All comparison constants are absolute.
\end{corollary}
\begin{proof}
The upper estimates follow from Corollary~\ref{cor:measure} uniformly
in $\mu$. The lower estimate follows by choosing $\mu=\lambda_2$
and applying Schmidt's theorem \eqref{eq:schmidt}; the all-rectangle
error dominates the star error since the test family contains all
anchored rectangles.
\end{proof}

The upper-bound proof below is self-contained. Its elementary splitting step is
the essential point. The relationship with the previous investigation,
support restrictions, and verification is discussed at the end.

\section{One ordered splitting lemma}
We formulate the finite construction directly; no optimal-transport
theorem is needed.

Let a block \(I\) of \(m\) consecutive rows be assigned a set of
\(m\) column indices
\[
S=\{s_1<\cdots<s_m\}.
\]
Split \(I\) into its first \(\ell\) rows \(I_L\) and remaining rows
\(I_R\), where \(1\le\ell<m\). Define the true column masses
\[
a_j=\sum_{i\in I}A_{ij},\qquad
l_j=\sum_{i\in I_L}A_{ij},\qquad
c_j=\sum_{b=1}^{j}a_b,\quad c_0=0.
\]
Then
\[
0\le l_j\le a_j,\qquad
\sum_j a_j=m,\qquad \sum_j l_j=\ell.
\]
On \([0,m]\), define \(f\) by
\[
f(u)=\frac{l_j}{a_j}
\quad\text{on }(c_{j-1},c_j)\text{ whenever }a_j>0,
\qquad G(u)=\int_0^u f(v)\,dv.
\]
Zero-length intervals are ignored. Thus \(G\) is nondecreasing and
1-Lipschitz, and
\begin{equation}
G(0)=0,\qquad G(m)=\ell,\qquad
G(c_j)=\sum_{b=1}^{j}l_b.
\label{eq:G}
\end{equation}

For \(r=0,\ldots,m\), put
\[
q_r=\left\lfloor G(r)+\frac12\right\rfloor.
\]
Since \(0\le G(r)-G(r-1)\le1\),
\[
q_r-q_{r-1}\in\{0,1\},\qquad q_0=0,\qquad q_m=\ell.
\]
Assign \(s_r\) to \(S_L\) if \(q_r-q_{r-1}=1\), and put
\(S_R=S\setminus S_L\). These sets have exactly the required sizes.

For a column cut \(j\), set
\[
b_j=|S\cap\{1,\ldots,j\}|,\qquad e(j)=b_j-c_j,
\]
and define the child errors by
\[
e_L(j)=|S_L\cap\{1,\ldots,j\}|-\sum_{b=1}^{j}l_b,
\qquad e_R(j)=e(j)-e_L(j).
\]

\begin{lemma}[Error interval]\label{lem:split}
The same partition \(S=S_L\sqcup S_R\) satisfies, simultaneously
for every \(j=0,\ldots,n\),
\begin{equation}
e_L(j),e_R(j)\in
\left[\min(0,e(j))-\frac12,\ \max(0,e(j))+\frac12\right].
\label{eq:interval}
\end{equation}
\end{lemma}
\begin{proof}
The elements of \(S\) below the column cut are precisely its first
\(b_j\) elements, so their left-child count is \(q_{b_j}\). By
\eqref{eq:G},
\begin{equation}
e_L(j)=q_{b_j}-G(c_j)
=\bigl(q_{b_j}-G(b_j)\bigr)+\bigl(G(b_j)-G(c_j)\bigr).
\label{eq:splitidentity}
\end{equation}
The first term is in \([-1/2,1/2]\). Because \(G\) is nondecreasing
and 1-Lipschitz, the second term lies between zero and
\(b_j-c_j=e(j)\). This proves the left-child claim. The interval
in \eqref{eq:interval} is invariant under \(x\mapsto e(j)-x\),
so the right-child claim follows from additivity.
\end{proof}

\paragraph{Transport interpretation.}
The variable \(u\) parametrizes the parent measure by cumulative
mass, and \(f(u)\) records the fraction belonging to its left child.
The \(r\)-th available column atom receives the color mass
\(G(r)-G(r-1)\). Across a given column cut, the transported child
mass differs from its original mass by \(G(b_j)-G(c_j)\).
It has the same sign as the parent error and no greater magnitude.
Nearest cumulative rounding adds at most one half. Importantly, the
construction of \(G,q_r,S_L\) is independent of the cut \(j\).

\paragraph{An alternative primitive used in the formalization.}
Write $L_j=\sum_{b\le j}l_b$. Instead of the integrated piecewise
linear interpolant one may use the finite formula
\begin{equation}\label{eq:cone}
 G_+(u)=\min_{0\le j\le n}\{L_j+\max(0,u-c_j)\}.
\end{equation}
The cumulative data satisfy $L_i\le L_j+\max(0,c_i-c_j)$ for all
$i,j$: for $i\le j$ this follows from monotonicity of $L$, and
otherwise it follows from domination of the child increments by
the parent increments. Evaluating \eqref{eq:cone} at $c_i$, each
term is therefore at least $L_i$ and the term $j=i$ attains it.
Each term is nondecreasing and 1-Lipschitz. For $u\le v$ the
minimum is nondecreasing, and evaluating the minimum at $v$ using
an index minimizing at $u$ shows $G_+(v)\le G_+(u)+v-u$.
Hence $G_+$ has every property of $G$ used in Lemma~\ref{lem:split},
including the endpoints $0,\ell$. It can replace $G$ everywhere
in the proof. The two interpolants may differ between consecutive
cumulative cuts, so the resulting permutations need not coincide.
This formulation avoids integration entirely and is the construction
used in the companion Lean code.

\section{A recursive error interval}
Build a balanced binary tree of consecutive row intervals. At a node
with \(m>1\) rows, its left child has \(\lfloor m/2\rfloor\) rows
and its right child has \(\lceil m/2\rceil\) rows. The height of
the tree is
\(h=\lceil\log_2 n\rceil\).

Assign all columns to the root and apply Lemma \ref{lem:split}
recursively. At every node \(v\), the assigned set \(S_v\) has
size \(|I_v|\), and its two child sets partition it. Each leaf
therefore has exactly one column, and the leaves give a permutation
matrix \(P\).

Fix a column cut \(j\). Let
\[
e_v=|S_v\cap\{1,\ldots,j\}|-
\sum_{a\in I_v,\ b\le j}A_{ab}.
\]
The final permutation entries below \(v\) use exactly \(S_v\),
so this is also the discrepancy of the whole row interval \(I_v\).
If \(v\) has children \(L,R\), then \(e_v=e_L+e_R\).

Let \(H_v\) be the height of the subtree at \(v\), and let
\(E_v(k)\) be the discrepancy on its first \(k\) rows and the
fixed column prefix:
\[
E_v(k)=\sum_{\substack{a\text{ among first }k\text{ rows of }I_v\\b\le j}}
(P_{ab}-A_{ab}),\qquad 0\le k\le |I_v|.
\]

\begin{lemma}[Prefix interval]\label{lem:prefix}
For every node \(v\) and every \(k\),
\begin{equation}
E_v(k)\in
\left[\min(0,e_v)-\frac{H_v}{2},\
\max(0,e_v)+\frac{H_v}{2}\right].
\label{eq:corridor}
\end{equation}
\end{lemma}
\begin{proof}
At a leaf, the two prefixes have errors \(0,e_v\), and \(H_v=0\).
Assume the claim for both children.

If the prefix is contained in \(L\), its error belongs to the
interval with endpoints \(0,e_L\), enlarged in both directions
by \(H_L/2\). By Lemma \ref{lem:split}, both endpoints are in
the interval with endpoints \(0,e_v\), enlarged by \(1/2\).
Since \(H_L+1\le H_v\), this gives \eqref{eq:corridor}.

If the prefix contains all of \(L\) and a prefix of \(R\), its
error is \(e_L+E_R(k-|I_L|)\). The inductive interval now has
endpoints \(e_L\) and \(e_L+e_R=e_v\), enlarged by \(H_R/2\).
Both endpoints again lie in the interval with endpoints \(0,e_v\),
enlarged by \(1/2\). Since \(H_R+1\le H_v\), the result follows.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:matrix}]
At the root, for every column cut \(j\),
\[
e_{\rm root}=j-\sum_{a=1}^{n}\sum_{b=1}^{j}A_{ab}=0,
\]
using the column sums of \(A\). Lemma \ref{lem:prefix} therefore
bounds every rectangular prefix error by \(h/2\).
\end{proof}

\paragraph{Why there is only one logarithm.}
Individual node errors need not stay bounded independently of depth.
What matters is their signed relationship. Equivalently,
\eqref{eq:interval} implies
\[
|e_L|+|e_R|\le |e_v|+1.
\]
Following one boundary path in the row tree spends only one unit of
this budget per level. Estimating each of the \(O(\log n)\)
canonical row blocks separately would discard this relationship and
create an unnecessary second logarithm.

\section{From matrices to arbitrary measures}\label{sec:measures}
\subsection{Permutons}
First suppose \(\mu\) has uniform marginals. Partition both axes
into \(n\) intervals of length \(1/n\), and put
\[
A_{ij}=n\mu\left(\left((i-1)/n,i/n\right]
\times\left((j-1)/n,j/n\right]\right).
\]
Boundary lines have zero mass, so the endpoint choices are harmless
here. The matrix is doubly stochastic. Apply Theorem
\ref{thm:matrix} and use the midpoint nodes
\[
z_i=\left(\frac{i-1/2}{n},\frac{\pi(i)-1/2}{n}\right),
\qquad Q=\frac1n\sum_{i=1}^{n}\delta_{z_i}.
\]
At every grid corner, the CDF error is at most \(h/(2n)\).

For arbitrary \((x,y)\), set
\[
k=\left\lfloor nx+\tfrac12\right\rfloor,\qquad
l=\left\lfloor ny+\tfrac12\right\rfloor.
\]
Then \(0\le k,l\le n\), and
\[
Q([0,x]\times[0,y])=Q([0,k/n]\times[0,l/n]).
\]
This includes midpoint ties, because the formula chooses the upper
grid boundary. Uniform marginals give
\[
\left|\mu([0,x]\times[0,y])-
\mu([0,k/n]\times[0,l/n])\right|
\le |x-k/n|+|y-l/n|\le1/n.
\]
Hence \(d_*(\mu,Q)\le(h/2+1)/n\).

If \(\widehat\pi\) denotes the permutation permuton obtained by
spreading mass \(1/n\) uniformly over each occupied grid square,
the same matrix estimate gives
\[
d_{\rect}(\mu,\widehat\pi)\le\frac{2h+8}{n}.
\]
Indeed, at grid corners the CDF error is still at most \(h/(2n)\).
Between a query and its lower grid corner, both permutons' CDF
increments lie in \([0,2/n]\), so their difference costs at most
\(2/n\). This gives an \(O(\log n/n)\) bound in the permutation
approximation formulation of \cite{Maga} as well.

\subsection{Marginal atoms and quantile pushforward}
Now let \(\mu\) be arbitrary, and let \(F_1,F_2\) be its marginal
CDFs. For \((X,Y)\sim\mu\) and independent uniforms \(S,T\), put
\[
U=F_1(X-)+S\bigl(F_1(X)-F_1(X-)\bigr),
\]
\[
V=F_2(Y-)+T\bigl(F_2(Y)-F_2(Y-)\bigr).
\]
The law \(\widetilde\mu\) of \((U,V)\) is a permuton, by the
distributional transform (see \cite{Ruschendorf}). Define
\[
q_i(u)=\inf\{x\in[0,1]:F_i(x)\ge u\}\quad(u>0),\qquad q_i(0)=0.
\]
These maps are nondecreasing and measurable. For completeness,
consider a single coordinate $X$ with CDF $F$ and randomized CDF
$U$. For $0<t<1$, put $a=q(t)$, so that
$F(a-)\le t\le F(a)$, by the definition of the generalized inverse
and right continuity. On $\{X<a\}$ we have $U<t$; on $\{X>a\}$
we have $U\ge t$. On $\{X=a\}$ the conditional law of $U$ is
uniform on $[F(a-),F(a)]$ when the atom has positive mass. Consequently
\[
 \Pr(U<t)=F(a-)+t-F(a-)=t.
\]
If the atom is absent, $F(a-)=t$ and the same equality holds.
Thus $U$ is uniform, including when $F$ has jumps. The inverse
identity $q(u)\le x\iff u\le F(x)$ for $u,x\in[0,1]$ follows
from right continuity and the convention $q(0)=0$.
In particular $q(U)$ has CDF $F$. Since $U\le F(X)$, we also
have $q(U)\le X$; equality of their laws (and hence their means)
implies $q(U)=X$ almost surely. Applying this independently to
both coordinates of the same original random vector proves
\[
(q_1,q_2)_\#\widetilde\mu=\mu.
\]
The identity \(q_i(u)\le x\iff u\le F_i(x)\) shows that preimages
of closed initial rectangles are closed initial rectangles. Thus
\[
d_*\bigl(\mu,(q_1,q_2)_\#Q\bigr)
\le d_*(\widetilde\mu,Q).
\]
The pushforward preserves the \(n\) equal weights, although nodes
may coincide. This proves the star estimate in Corollary
\ref{cor:measure}. For arbitrary rectangles, inclusion--exclusion
and one-sided limits give \(d_{\rect}\le4d_*\), proving the second
estimate.

\paragraph{All endpoint conventions.}
For finite measures, a bound for closed anchored rectangles gives
exactly the same bound on products of measurable lower subsets of
$[0,1]$. Such sets are empty, the full interval, or an initial
interval $[0,a]$ or $[0,a)$. Open initial intervals are increasing
unions of closed initial intervals (with the empty set handled
separately); continuity from below gives the claim. Coordinatewise
monotone measurable maps pull lower sets back to lower sets.
This proves the transport bound even for a different version of
the generalized inverse which may have different values on
individual boundary levels. For arbitrary rectangles, write the
interval in each coordinate as the difference of two nested lower
sets, for example $[a,b]=[0,b]\setminus[0,a)$.
Expanding the product of differences gives four lower-set products,
and the triangle inequality yields $d_{\rect}\le4d_*$.
This includes atoms on any face, singleton closed intervals, and
all choices of open or closed endpoints. Equivalently, for finite
measures every such rectangle is an increasing union of closed
rectangles (or is empty), so the supremum over closed rectangles
already controls all the endpoint conventions.

\section{Scope and implementation}
\subsection{Consequences for permuton approximation and integration}
Maga \cite[Theorem 1.1]{Maga} obtains $D_n(\mu)=O(\log^{3/2}n/n)$
for arbitrary permutons, where $D_n$ minimizes the rectangular
distance to the spread-out permutation permuton. The grid estimate
in Section~\ref{sec:measures} improves this to a universal
$D_n(\mu)\le(2\lceil\log_2 n\rceil+8)/n$. This is optimal as a
worst-permuton order: replacing a spread-out permutation permuton by
its midpoint empirical measure changes any anchored CDF by at most
$2/n$ (only the two partial coordinate strips can contribute).
Schmidt's lower bound for the midpoint empirical measure of
$\lambda_2$, followed by the triangle inequality, then gives
$D_n(\lambda_2)=\Omega(\log n/n)$. Thus this improves the earlier
universal upper bound while leaving open finer measure-specific rates,
for example for the biased Brownian separable permuton.

The generalized Koksma--Hlawka inequality of Aistleitner and Dick
\cite{ADKH} also gives an immediate quadrature consequence. For the
usual compatible Hardy--Krause variation convention, the nodes in
Corollary~\ref{cor:measure} satisfy
\[
 \left|\int f\,d\mu-\frac1n\sum_{i=1}^n f(z_i)\right|
 \le\frac{\frac12\lceil\log_2 n\rceil+1}{n}
       \operatorname{Var}_{HK}(f)
\]
for functions covered by that inequality. We use the version for
arbitrary Borel measures and closed anchored boxes; the appropriate
regularity and variation convention is that of \cite{ADKH}.
This is a consequence of an external theorem, not an additional
formalized result. The construction provides nodes for each $n$
separately, not a single infinite sequence with every initial
segment satisfying the same bound.

\subsection{Support and weights}
The construction may change the pairing of the two coordinate
lists. It preserves row and column totals but need not preserve
zero entries of \(A\). Thus it does not yield a support-restricted
coloring or halving theorem. This distinction is essential to its
compatibility with Tusn\'ady-type lower bounds.

The resulting approximation has exactly \(n\) equal weights
\(1/n\). No variable positive or signed weights are required.
The upper bounds consequently also apply to either larger class
of admissible weights, when those classes include equal weights.

Only the second coordinate is transported, and its prefixes are
linearly ordered. In higher dimensions, the remaining coordinate
rectangles are not the initial intervals of one order; the single
monotone 1-Lipschitz function \(G\) no longer controls all queries.
The proof therefore has a genuinely planar step and does not
contradict Ullrich's higher-dimensional result \cite{Ullrich}.

\subsection{A finite check of the freedom to use zero cells}
For
\[
\sigma=(5,2,7,8,6,4,3,1),\qquad
\tau=(3,6,4,1,2,8,5,7),\qquad A=(P_\sigma+P_\tau)/2,
\]
the algorithm produces
\[
\pi=(1,5,3,7,2,6,4,8).
\]
Its exact prefix error is \(1\), below the general bound \(3/2\).
Seven of its eight occupied cells are zero cells of \(A\).
This is the finite obstruction from the earlier investigation.
In the present audit, exhaustive enumeration of all $8!=40320$
permutations using integer-scaled prefix sums confirmed that the
minimum prefix error is exactly one. Both the original linear
interpolant and the alternative cone formula \eqref{eq:cone}
produced the stated permutation in an exact rational implementation.

For a permutation input, the algorithm returns it exactly: at
each node the assigned columns agree with the original permutation,
so $b_j=c_j$ and interpolation followed by integer rounding gives
the original child counts. For the uniform matrix at a power-of-two
size, the piecewise-linear construction gives the usual bit-reversal
permutation: every balanced split has $G(r)=r/2$, selecting precisely
the odd ranks for the left child and the even ranks for the right.
Iteration reverses the binary digits of the zero-based row index.

\subsection{Exact implementation and proof audit}
The original research draft describes a standalone Python script
\texttt{quantile\_tree\_rounding.py} using exact rational arithmetic,
with tests of the ordered splitting invariant and the final bound
on sparse and dense inputs, zero entries, rounding ties, and odd
and even sizes. That script was not supplied in the present
archive, so those historical test claims have not been independently
reproduced as a suite. The specific eight-row example above was
independently reimplemented and checked in exact arithmetic.
The mathematical proof applies to arbitrary real inputs, not merely
to rational inputs. Computational tests do not replace the proof.
The Lean formalization is discussed separately in the appendix.

\paragraph{Related rounding literature.}
Classical two-way rounding (Knuth \cite{Knuth}) balances prefixes
of two linear orderings of a vector. Classical matrix rounding
preserves or controls row and column sums and often the sums of
individual row or column intervals while imposing cellwise rounding
constraints; see Bacharach \cite{Bacharach} and Doerr, Friedrich,
Klein and Osbild \cite{Doerr}. Neither such row/column control nor
ordinary Birkhoff decomposition alone gives a simultaneous
$O(\log n)$ bound on all two-dimensional prefixes for a single
permutation matrix. Our construction preserves both marginals but
permits new nonzero cells, and its recursion controls sums across
many rows. We do not claim priority for nearest-integer rounding,
monotone interpolation, or the distributional transform individually.
The potentially new contribution is their combination with the
signed recursive interval estimate to obtain the sharp universal
planar rate.

\begin{remark}[Integer transportation matrices]
The same argument applies to any nonnegative rectangular real
matrix with integer row and column sums. At the root, use one
labelled unit atom for each unit of each column sum. Leaves receive
their prescribed integer row totals. With \(r\) rows, a
nonnegative integer matrix with the same marginals and prefix
error at most \(\frac12\lceil\log_2r\rceil\) results. Repeated
column labels cause no change in the proof. The output is not
required to round each cell to its floor or ceiling.
In the splitting formulas, \(m\) now denotes the parent's total
integer mass. A node of mass zero receives no atoms; a child of
mass zero or of full parent mass uses \(G\equiv0\) or \(G(u)=u\),
respectively. This also handles zero rows.
\end{remark}

\appendix
\section{Scope of the Lean formalization and source audit}\label{sec:lean}

\paragraph{Availability.}
The Lean project and its verification report were
generated prior to the initial submission of this
manuscript, but are not included in the present deposit.
The source files and verification artifacts will be
made publicly available separately. The SHA-256 hash
recorded below identifies the existing project archive.

The supplied Lean project contains the entire dependency chain for
Theorem~\ref{thm:matrix} and Corollary~\ref{cor:measure}. The key
statements were inspected in the source files, including definitions
and proof bodies, rather than only in the verification report.
The proof is noncomputable in Lean's sense: it is an existence
formalization over arbitrary real inputs, not an extracted algorithm.

\subsection{Definitions and correspondence}
In the namespace \texttt{Planar}, \texttt{Square} is the product of
two unit-interval subtypes with their Borel measurable structures.
For $z:\texttt{Fin n}\to\texttt{Square}$ the empirical measure is
$(n:\texttt{ENNReal})^{-1}\cdot\sum_i\delta_{z_i}$.
The theorem \texttt{empirical\_real\_apply} identifies its mass on
each measurable set with the count divided by $n$.
The Lean \texttt{starError} is the real supremum of absolute CDF
differences over real cuts (outside-square cuts are empty or clamp
to the boundary), while \texttt{rectangleError} is the real supremum
over all closed rectangles, parameterized by endpoint pairs in the
square. Reversed endpoints yield empty rectangles.
The two \texttt{equalWeight...Error} definitions are actual real
infima over all functions $\texttt{Fin n}\to\texttt{Square}$.
In particular, no restriction on support, density, rationality,
atomlessness, or uniform marginals of the final measure is hidden
in the definitions. The proof requires $n>0$ and checks boundedness
of the relevant supremum and infimum sets.

\noindent\textbf{Ordered splitting.} \texttt{QuantileSplit.lean} proves the
properties of the alternative primitive \eqref{eq:cone}, nearest
integer rounding, and \texttt{quantile\_split\_exists\_nat}.
The integer child cumulative function is constructed, not assumed;
all column cuts are controlled simultaneously.

\noindent\textbf{Recursive interval.} \texttt{TreeCorridor.lean} proves the
list form of the interval estimate, equivalent to
$|p|+|e-p|\le |e|+H$ for a prefix error $p$ and total error $e$.
\texttt{CumulativeRounding.lean} proves the local split variation
bound and recursively constructs the rounded cumulative rows with
prescribed parent totals and the simultaneous list-prefix budget.
This is the equivalent signed-error argument in
Lemmas~\ref{lem:split}--\ref{lem:prefix}.

\noindent\textbf{Permutation and matrix.} \texttt{PermutationExtraction.lean}
extracts a bijection from integer unit CDFs whose aggregate is the
column index. \texttt{MatrixCDF.lean}, \texttt{ListMatrixBridge.lean}
and \texttt{MatrixRounding.lean} relate those row CDFs and lists to
actual matrix and permutation prefixes. The theorem
\texttt{doublyStochastic\_rounding\_clog} has the exact real-matrix
hypotheses and the bound of Theorem~\ref{thm:matrix}.

\noindent\textbf{Uniform marginal measures.} \texttt{MeasureTransfer.lean}
proves the grid cell matrix and marginal identities.
\texttt{PermutonApproximation.lean} constructs midpoint nodes and
proves the $1/n$ off-grid error, including ties.

\noindent\textbf{Arbitrary marginals.} The modules \texttt{RandomizedCDF.lean},
\texttt{QuantileFoundation.lean}, \texttt{QuantileLaw.lean}, and
\texttt{CopulaLift.lean} construct and verify the randomized CDF,
the right-quantile law, and the joint lift. The chosen right quantile
uses a strict-sublevel-set relation and can differ at individual
levels from the generalized inverse in the prose proof; the required
pushforward identity and monotonicity are proved without assuming
atomlessness. The inverse is established almost everywhere in the
joint construction.

\noindent\textbf{Endpoints and discrepancy.} \texttt{EndpointTransfer.lean}
proves the passage to all measurable lower sets. The general
four-term rectangle-difference estimate is in
\texttt{MeasureTransfer.lean}. \texttt{Discrepancy.lean} defines the
actual suprema and infima and relates bounds for witnesses to them.
The explicit rectangle supremum is over closed rectangles; the
stronger lower-set bound implies the same upper estimate for any
endpoint convention.

\noindent\textbf{Assembly.} \texttt{Main.lean} proves both simultaneous witness
bounds and the unconditional infimum bounds for every Borel probability
measure and every positive integer $n$.

\subsection{Main checked statements}
The relevant names are
\begin{quote}\small\ttfamily
Planar.doublyStochastic\_rounding\_clog\par
Planar.exists\_copula\_lift\par
Planar.exists\_equalWeight\_lowerStarBound\_clog\par
Planar.planar\_equal\_weight\_approximation\_clog\par
Planar.planar\_gates\_of\_hell\_bound
\end{quote}
The last theorem, in ordinary mathematical notation, states
\[
 \forall\mu\in\mathcal P([0,1]^2),\quad\forall n\ge1,\qquad
 e_n^*(\mu)\le\frac{\operatorname{clog}_2(n)/2+1}{n},\qquad
 e_n(\mu)\le\frac{2\operatorname{clog}_2(n)+4}{n},
\]
where $\operatorname{clog}_2(n)=\lceil\log_2 n\rceil$.
The preceding witness theorem establishes both inequalities for a
single empirical measure. The displayed statements do not
assert the asymptotic lower bound for Lebesgue measure, which is an
external application of Schmidt's theorem in this draft.

The following supplementary parts are not separately established
in the supplied Lean sources: the explicit eight-row computation,
bit-reversal and exact-permutation-input properties of the linear
algorithm, the integer-transportation-matrix generalization, the
spread-out permutation permuton estimate, the finite-$n$ example
in Section~\ref{sec:intro}, the quadrature consequence, and the
literature/priority assertions. These are mathematical observations,
consequences, or independent computations, not additional claimed
kernel-checked statements. The finite minimum and right quantile
in Lean are alternatives to, not literal implementations of, every
formula in the human-language proof.

\subsection{Verification evidence and reproducibility}
The accompanying archive pins Lean 4.19.0 and mathlib revision
\begin{quote}\small\ttfamily
c44e0c8ee63ca166450922a373c7409c5d26b00b
\end{quote}
The supplied logs record successful runs of
\begin{verbatim}
lake build
lake env lean --trust=0 AxiomAudit.lean
\end{verbatim}
and report that all fifteen principal declarations depend only on
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
In particular, the printed lists contain no \texttt{sorryAx}.
The supplied verification script can be rerun using
\begin{verbatim}
python3 verify.py --fetch-cache
\end{verbatim}
from the project root with the pinned Lean/Lake toolchain installed.

In the present independent source audit, the archive SHA-256 was
recomputed and matched the external verification report:
\begin{quote}\small\ttfamily
\nolinkurl{d8e625f6755061084ea8fc9bbbc210a3b18beb4122a484e3a8b358c664203372}
\end{quote}
All nineteen Lean source-file hashes match the manifest, the
manifest covers all project Lean files, the standalone \texttt{Main.lean}
is byte-for-byte identical to its archived counterpart, and a
fresh token scan detected no admission, added axiom, unsafe proof
replacement or \texttt{native\_decide} in those files. The dependency
revision agrees with the manifest and the supplied logs.
These checks confirm the correspondence and internal consistency
of the source and reported verification evidence; they do not
authenticate the provenance of the logs or replace a new kernel run.
A fresh Lean build was not possible in the audit environment because
Lean/Lake were absent and network access to GitHub failed.
Accordingly the build and axiom-check success are reported results
from the supplied verification artifacts, not newly reproduced
compiler results. The expanded prose source itself was checked for
LaTeX compilation separately.

\end{document}